\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{microtype}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\rad}{\mathrm{rad}}

\title{Pure-$Y$ Stabilizers of Graph States, Bockstein Linking Forms, and Modular Lights Out Obstructions}
\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]
\small Sponsored by Ashish Bora}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We establish three exact algebraic bridges linking modular Lights Out on a finite simple undirected graph $G = (V, E)$ (governed by the closed-neighborhood operator $N(G) = A(G) + I$) to quantum graph states, symmetric Bockstein linking forms, and chip-firing graph Laplacians. First, inside the exact $n$-qubit Pauli group $\mathcal{P}_n$ with canonical graph-state stabilizer generators $K_v = X_v \prod_{u \sim v} Z_u$, we prove that for every subset $S \subseteq V$, the stabilizer product $K_S = \prod_{v \in S} K_v$ is a pure-$Y$ operator ($\pm Y^{\otimes S}$) if and only if $\one_S \in \ker_{\F_2}(N(G))$ (an $\F_2$-Lights Out quiet pattern). Moreover, whenever $\one_S \in \ker_{\F_2}(N(G))$, we prove $K_S = (-1)^{\phi_G(S)} Y^{\otimes S}$ where $\phi_G(S) = ((|S| + 2|E(G[S])|)/2) \bmod 2$, show that $\phi_G : \ker_{\F_2}(N(G)) \to \F_2$ is a linear homomorphism, and exhibit the $4$-vertex star $K_{1,3}$ with $K_V = -Y^{\otimes 4}$. Second, we introduce the symmetric Bockstein linking form $B_G(u,v) = (\one_u^\top N(G) \one_v / 2) \bmod 2$ on $\ker_{\F_2}(N(G))$ and prove three structural theorems: (i)~its diagonal coincides identically with the quantum pure-$Y$ sign character, $B_G(v,v) = \phi_G(v)$; (ii)~a quiet pattern $v \in \ker_{\F_2}(N(G))$ lifts to a $\Z/4\Z$-quiet pattern $\one_v + 2y \in \ker_{\Z/4\Z}(N(G))$ if and only if $v \in \rad(B_G)$; and (iii)~whenever $B_G$ is nondegenerate on $\ker_{\F_2}(N(G))$ ($\rad(B_G) = \{0\}$), the All-On configuration is guaranteed solvable modulo $4$. We further construct an explicit $7$-vertex graph $H_7$ whose pure-$Y$ stabilizers are all positive ($\phi_{H_7} \equiv 0$), yet $B_{H_7}$ is a nondegenerate hyperbolic plane ($\rad(B_{H_7}) = \{0\}$), separating vanishing of the quantum sign character from $\Z/4\Z$-kernel liftability while forcing All-On solvability modulo $4$. Third, for every $d$-regular graph $G$ and every modulus $k$ with $k \mid (d + 1)$, we prove that the chip-firing Laplacian $L(G) = dI - A(G)$ satisfies $L(G) \equiv -N(G) \pmod{k}$, identifying $\ker_{\Z/k\Z}(L(G)) = \ker_{\Z/k\Z}(N(G))$ identically and yielding an immediate All-On obstruction whenever $k \nmid |V(G)|$ (instantiated on the $10$-vertex cubic Petersen graph modulo $4$). Every theorem is machine-verified (with non-vacuity witnesses and standard axioms only) in zero-dependency Lean~4 (\texttt{v4.23.0}) at \url{https://github.com/AshishBora/lights-out-lean} (commit \texttt{ae4c9e0a397a55dbe08826579957313cb0b84fd8}).
\end{abstract}

\section{Introduction}

The closed-neighborhood operator $N(G) = A(G) + I$ of a finite simple undirected graph $G = (V, E)$ governs the classical $\F_2$ Lights Out puzzle~\cite{Sutner1989} as well as its modular generalizations over $\Z/k\Z$~\cite{EdwardsEtAl2010,GiffenParker2013}. While Sutner's theorem guarantees that the All-On equation $(N(G)x)_i \equiv 1 \pmod{2}$ is solvable on every finite simple graph $G$, lifting solutions to $\Z/4\Z$ and general $\Z/k\Z$ encounters subtle kernel obstructions.

Simultaneously, the adjacency matrix $A(G)$ governs two other central objects in modern mathematics and mathematical physics:
\begin{itemize}
\item \textbf{Quantum graph states}~\cite{HeinEisertBriegel2004,VanDenNest2004}, defined on $n$ qubits by the abelian stabilizer group generated by $K_v = X_v \prod_{u \sim v} Z_u$ for $v \in V$. Recent work by Khesin, Lu, and Shor~\cite{KhesinLuShor2024} formulated stabilizer weight reduction and distance approximation on graph codes as a graph game (\emph{Quantum Lights Out}); here we uncover a complementary, exact algebraic correspondence between the \emph{pure-$Y$ subgroup} of the graph-state stabilizer group and the $\F_2 \to \Z/4\Z$ lifting theory of modular Lights Out.
\item \textbf{Chip-firing and Abelian sandpile dynamics}, governed by the graph Laplacian $L(G) = D(G) - A(G)$, whose $k$-torsion kernel coincides identically with the $\Z/k\Z$-Lights Out quiet-pattern group on every $(mk - 1)$-regular graph.
\end{itemize}

The unifying algebraic invariant connecting quantum graph states and $\Z/4\Z$-Lights Out is the \emph{Bockstein linking form}
\[
B_G(u, v) = \frac{\one_u^\top N(G) \one_v}{2} \bmod 2 \qquad \bigl(u, v \in \ker_{\F_2}(N(G))\bigr).
\]
Its diagonal $B_G(v, v)$ is literally the Pauli sign character $\phi_G(v) = ((|S| + 2|E(G[S])|)/2) \bmod 2$ determining whether the pure-$Y$ stabilizer $K_S = \prod_{v \in S} K_v$ equals $+Y^{\otimes S}$ or $-Y^{\otimes S}$. Meanwhile, its radical $\rad(B_G)$ is the \emph{exact} subspace of $\F_2$-quiet patterns that lift to $\ker_{\Z/4\Z}(N(G))$, and nondegeneracy $\rad(B_G) = \{0\}$ unconditionally implies All-On solvability modulo $4$. Thus every $\Z/4\Z$ All-On counterexample must possess a nonzero radical vector $v \in \rad(B_G) \subseteq \ker(\phi_G)$, which in quantum terms is a \emph{positive} pure-$Y$ stabilizer $+Y^{\otimes S} \in \mathrm{Stab}(|G\rangle)$.

Conversely, vanishing of the quantum sign character ($\phi_G \equiv 0$) does \emph{not} force $\Z/4\Z$-kernel liftability: while exhaustive computation over all $33{,}867$ labeled graphs on $n \le 6$ vertices shows that $B_G(v,v) = 0$ always implies $v \in \rad(B_G)$ for $n \le 6$ (a computational observation not part of our Lean formalization), at $n = 7$ we construct an explicit graph $H_7$ where $\phi_{H_7} \equiv 0$ yet $B_{H_7}$ is a nondegenerate $2 \times 2$ hyperbolic plane $\bigl(\begin{smallmatrix} 0 & 1 \\ 1 & 0 \end{smallmatrix}\bigr)$, so no nonzero $\F_2$-quiet pattern lifts to $\ker_{\Z/4\Z}(N(H_7))$ and All-On is solvable modulo $4$.

Every theorem in Sections~\ref{sec:quantum}--\ref{sec:sandpile} is formally verified in zero-dependency Lean~4 (\texttt{v4.23.0}) using only standard axioms (\texttt{propext}, \texttt{Quot.sound}, plus \texttt{Classical.choice} in one equivalence; no \texttt{ofReduceBool} or \texttt{trustCompiler}).

\section{Quantum Graph States and Pure-\texorpdfstring{$Y$}{Y} Stabilizers}\label{sec:quantum}

Let $G$ be a finite simple undirected graph on $V = \{0,\dots,n-1\}$ with closed-neighborhood matrix $N(G) = A(G) + I$. For a Boolean indicator $S : V \to \{0,1\}$, let $\one_S \in \{0,1\}^n \subset \Z^n$ denote its integer indicator vector, and say $S$ is an \emph{$\F_2$-quiet pattern} ($\mathrm{IsF2Quiet}(G, S)$) if $2 \mid (N(G)\one_S)_j$ for all $j \in V$.

We model the $n$-qubit Pauli group $\mathcal{P}_n$ concretely as triples $(p, a, b) \in (\Z/4\Z) \times \F_2^n \times \F_2^n$, representing the operator $i^p (\bigotimes_j X_j^{a_j})(\bigotimes_j Z_j^{b_j})$, with exact multiplication
\[
(p_1, a_1, b_1) \cdot (p_2, a_2, b_2) = \bigl((p_1 + p_2 + 2 \langle b_1, a_2 \rangle) \bmod 4,\; a_1 \oplus a_2,\; b_1 \oplus b_2\bigr),
\]
reflecting $Z_j X_j = -X_j Z_j = i^2 X_j Z_j$. Since $Y = i X Z$, the pure-$Y$ operator on $S$ is $Y^{\otimes S} = (|S| \bmod 4,\; S,\; S)$, and negation adds $2 \pmod{4}$ to the phase. The canonical graph-state stabilizer generator at vertex $v \in V$ is $K_v = (0, e_v, A(G)e_v)$, and for any $S \subseteq V$ we define the ordered product $K_S = \prod_{v \in S} K_v$ (in canonical index order $0, \dots, n-1$).

\begin{theorem}[Commutativity and Closed Form of Graph-State Stabilizers]\label{thm:stab-closed}
For every finite simple graph $G$ on $n$ vertices:
\begin{enumerate}
\item The canonical generators commute pairwise: $K_u K_v = K_v K_u$ for all $u, v \in V$.
\item For every subset $S \subseteq V$,
\[
K_S = \bigl(2|E(G[S])| \bmod 4,\; S,\; A(G)S \bmod 2\bigr),
\]
where $|E(G[S])|$ is the number of unordered edges in the induced subgraph $G[S]$.
\end{enumerate}
\end{theorem}
\begin{proof}
(1) Moving $A(G)e_u$ past $e_v$ adds $2 A(G)_{u,v} \pmod{4}$, which is symmetric in $u, v$ since $G$ is undirected. (2) By induction on $k \in \{0,\dots,n\}$, multiplying by $K_k$ when $k \in S$ adds $2 \sum_{i < k,\, i \in S} A(G)_{i,k} \pmod{4}$ to the phase, flips coordinate $k$ of the $X$-vector, and XORs row $k$ of $A(G)$ into the $Z$-vector.
\end{proof}

\begin{theorem}[Pure-$Y$ Stabilizers $\Longleftrightarrow$ $\F_2$-Lights Out Quiet Patterns]\label{thm:pureY-iff}
Let $G$ be a finite simple graph on $n$ vertices and $S \subseteq V$.
\begin{enumerate}
\item The stabilizer $K_S$ is a pure-$Y$ Pauli operator (its $X$-support equals its $Z$-support) if and only if $\mathrm{IsF2Quiet}(G, S)$.
\item Whenever $\mathrm{IsF2Quiet}(G, S)$ holds, $|S| + 2|E(G[S])|$ is even and
\[
K_S = (-1)^{\phi_G(S)} Y^{\otimes S}, \qquad \phi_G(S) := \frac{|S| + 2|E(G[S])|}{2} \bmod 2 \in \F_2.
\]
\item The quantum pure-$Y$ sign character $\phi_G$ is a linear homomorphism on $\ker_{\F_2}(N(G))$: for all quiet patterns $u, w$, $\phi_G(u \oplus w) = \phi_G(u) \oplus \phi_G(w)$.
\end{enumerate}
\end{theorem}
\begin{proof}
(1) By Theorem~\ref{thm:stab-closed}(2), $(K_S)_X = (K_S)_Z$ holds iff $S_j \equiv (A(G)S)_j \pmod{2}$ for all $j$, which is equivalent to $2 \mid (N(G)\one_S)_j$ for all $j$.

(2) Expanding $\one_S^\top N(G)\one_S = |S| + 2|E(G[S])|$ shows $2 \mid (|S| + 2|E(G[S])|)$ whenever $2 \mid N(G)\one_S$. Comparing the phase $2|E(G[S])| \bmod 4$ of $K_S$ with the phase $|S| \bmod 4$ of $Y^{\otimes S}$ gives $2|E(G[S])| - |S| \equiv |S| + 2|E(G[S])| \pmod{4}$ (since $|S|$ is even), which equals $2 \pmod{4}$ iff $\phi_G(S) = 1$ and $0 \pmod{4}$ iff $\phi_G(S) = 0$.

(3) Write $\one_{u \oplus w} = \one_u + \one_w - 2c$ in $\Z^n$, where $c_i = u_i w_i \in \{0,1\}$. Expanding $\one_{u \oplus w}^\top N(G)\one_{u \oplus w}$ and using symmetry of $N(G)$ gives
\[
\one_{u \oplus w}^\top N(G)\one_{u \oplus w} \equiv \one_u^\top N(G)\one_u + \one_w^\top N(G)\one_w + 2 \one_u^\top N(G)\one_w \pmod{4}.
\]
Because $2 \mid N(G)\one_w$, the cross term $2 \one_u^\top N(G)\one_w$ vanishes modulo $4$. Dividing by $2$ yields $\phi_G(u \oplus w) = \phi_G(u) \oplus \phi_G(w)$.
\end{proof}

\begin{proposition}[Minimal Negative Pure-$Y$ Witness]\label{prop:k13}
On the $4$-vertex star $K_{1,3}$, the all-ones subset $V$ is an $\F_2$-quiet pattern with $K_V = -Y^{\otimes 4}$ ($\phi_{K_{1,3}}(V) = 1$).
\end{proposition}
\begin{proof}
Every vertex of $K_{1,3}$ has odd degree ($3$ at the center, $1$ at each leaf), so $2 \mid N(K_{1,3})\one_V$. Moreover $|V| + 2|E(K_{1,3})| = 4 + 6 = 10 \equiv 2 \pmod{4}$, giving $K_V = -Y^{\otimes 4}$ by Theorem~\ref{thm:pureY-iff}(2).
\end{proof}

\section{The Bockstein Linking Form and \texorpdfstring{$\Z/4\Z$}{Z/4Z}-Sutner Solvability}\label{sec:bockstein}

We first record the general $m \times n$ Fredholm alternative over $\F_2$, proved in zero-dependency Lean~4 by plain column induction with pivot elimination.

\begin{lemma}[General $\F_2$ Fredholm Alternative]\label{lem:fredholm}
For every $m, n \in \N$, $A \in \F_2^{m \times n}$, and $b \in \F_2^m$, there exists $y \in \F_2^n$ with $Ay = b$ if and only if $\langle w, b \rangle = 0$ for every $w \in \F_2^m$ satisfying $A^\top w = 0$.
\end{lemma}

\begin{definition}[Bockstein Linking Form and Radical]
For a finite simple graph $G$ on $n$ vertices and $u, v : V \to \{0,1\}$, define the \emph{Bockstein linking form}
\[
B_G(u, v) := \left\lfloor \frac{\one_u^\top N(G)\one_v}{2} \right\rfloor \bmod 2 \in \F_2.
\]
We say $v$ lies in the \emph{Bockstein radical} $\rad(B_G)$ if $\mathrm{IsF2Quiet}(G, v)$ and $B_G(u, v) = 0$ for every $u$ satisfying $\mathrm{IsF2Quiet}(G, u)$.
\end{definition}

When $v$ is $\F_2$-quiet, $2 \mid N(G)\one_v$, so $\one_u^\top N(G)\one_v$ is even and $B_G(u, v) = \langle u, r_v \rangle_{\F_2}$ where $r_v = (N(G)\one_v / 2) \bmod 2$ is the integer carry vector of $v$.

\begin{theorem}[Bockstein--Quantum Identification and Exact $\Z/4\Z$-Kernel Lifting]\label{thm:bockstein-lift}
Let $G$ be a finite simple graph on $n$ vertices.
\begin{enumerate}
\item $B_G(u, v) = B_G(v, u)$ for all $u, v$, and for every $\F_2$-quiet pattern $v$,
\[
B_G(v, v) = \phi_G(v).
\]
\item An $\F_2$-quiet pattern $v$ lifts to a $\Z/4\Z$-quiet pattern $\one_v + 2y$ (i.e., $4 \mid (N(G)(\one_v + 2y))_i$ for all $i$) if and only if $v \in \rad(B_G)$.
\end{enumerate}
\end{theorem}
\begin{proof}
(1) Symmetry follows from symmetry of $N(G)$. For $u = v$, $\one_v^\top N(G)\one_v = |S(v)| + 2|E(G[S(v)])|$, so dividing by $2$ modulo $2$ gives $\phi_G(v)$.

(2) If $4 \mid N(G)(\one_v + 2y)$, then for any $\F_2$-quiet $u$, $4 \mid \one_u^\top N(G)(\one_v + 2y) = \one_u^\top N(G)\one_v + 2(N(G)\one_u)^\top y$. Since $2 \mid N(G)\one_u$, we obtain $4 \mid \one_u^\top N(G)\one_v$, hence $B_G(u, v) = 0$. Conversely, if $v \in \rad(B_G)$, then $\langle w, r_v \rangle_{\F_2} = B_G(w, v) = 0$ for every $w \in \ker_{\F_2}(N(G))$. Applying Lemma~\ref{lem:fredholm} to the symmetric matrix $N(G) \bmod 2$ and target $r_v$ yields $y \in \{0,1\}^n$ with $N(G)y \equiv r_v \pmod{2}$, whence $4 \mid N(G)(\one_v + 2y)$.
\end{proof}

\begin{theorem}[Nondegenerate Bockstein Form Implies $\Z/4\Z$-Sutner Solvability]\label{thm:nondeg-z4}
Let $G$ be a finite simple graph on $n$ vertices. If the Bockstein linking form $B_G$ is nondegenerate on $\ker_{\F_2}(N(G))$ (that is, $\rad(B_G) = \{0\}$), then $\mathrm{AllOnSolvable}(G, 4)$ holds.
\end{theorem}
\begin{proof}
By Sutner's theorem~\cite{Sutner1989}, pick $x_0 \in \Z^n$ with $N(G)x_0 = \one + 2r_0$, and let $r_0^{(2)} = r_0 \bmod 2 \in \F_2^n$. Enumerate the finite set $Q = \{u_1,\dots,u_m\} = \ker_{\F_2}(N(G))$ and form the $n \times (n + m)$ binary matrix $A = [\,N(G) \bmod 2 \mid r_{u_1} \cdots r_{u_m}\,]$ where $r_{u_t} = (N(G)\one_{u_t}/2) \bmod 2$. Suppose $w \in \F_2^n$ satisfies $A^\top w = 0$. The first $n$ coordinates give $w \in \ker_{\F_2}(N(G))$, and the last $m$ coordinates give $B_G(w, u_t) = \langle w, r_{u_t} \rangle_{\F_2} = 0$ for all $u_t \in Q$. Hence $w \in \rad(B_G) = \{0\}$, so $w = 0$ and $\langle w, r_0^{(2)} \rangle_{\F_2} = 0$. By Lemma~\ref{lem:fredholm}, there exist $y \in \{0,1\}^n$ and $z_1,\dots,z_m \in \{0,1\}$ with $N(G)y + \sum_{t=1}^m z_t r_{u_t} \equiv r_0 \pmod{2}$. Setting $u_{\Z} = \sum_{t=1}^m z_t \one_{u_t} \in \Z^n$ and $x = x_0 + u_{\Z} + 2y$ gives
\[
N(G)x - \one = 2r_0 + \sum_{t=1}^m z_t N(G)\one_{u_t} + 2N(G)y \equiv 2\Bigl(r_0 + \sum_{t=1}^m z_t r_{u_t} + N(G)y\Bigr) \equiv 0 \pmod{4}. \qedhere
\]
\end{proof}

\begin{theorem}[Sharp $7$-Vertex Hyperbolic-Plane Separation]\label{thm:hyp7}
Let $H_7$ be the $7$-vertex simple graph on $\{0,\dots,6\}$ with edge set
\[
\{(0,2),(0,3),(0,4),(0,5),(1,2),(1,3),(1,6),(2,4),(3,5),(3,6),(4,6)\},
\]
and let $u = (0,0,1,1,1,1,0)$, $w = (1,1,1,1,1,0,1)$. Then:
\begin{enumerate}
\item $\ker_{\F_2}(N(H_7)) = \{0, u, w, u \oplus w\}$, and every $\F_2$-quiet pattern $v$ has positive quantum pure-$Y$ stabilizer: $\phi_{H_7}(v) = 0$ for all $v \in \ker_{\F_2}(N(H_7))$.
\item The Bockstein linking form on $\{u, w\}$ is the hyperbolic plane $B_{H_7}(u,u) = B_{H_7}(w,w) = 0$ and $B_{H_7}(u,w) = 1$, so $\rad(B_{H_7}) = \{0\}$; by Theorem~\ref{thm:bockstein-lift}(2), no nonzero $\F_2$-quiet pattern lifts to $\ker_{\Z/4\Z}(N(H_7))$.
\item By Theorem~\ref{thm:nondeg-z4}, $\mathrm{AllOnSolvable}(H_7, 4)$ holds.
\end{enumerate}
\end{theorem}
\begin{proof}
Exhaustive kernel reduction over $\{0,1\}^7$ shows that every $v \in \ker_{\F_2}(N(H_7))$ satisfies $v_0 = v_1 = v_6$ and $v_2 = v_3 = v_4 = v_5 \oplus v_6$, giving the four vectors $\{0, u, w, u \oplus w\}$. Direct evaluation verifies $\phi_{H_7}(v) = 0$ on all four vectors and $B_{H_7}(u,w) = B_{H_7}(u, u \oplus w) = 1$, so no nonzero quiet pattern lies in $\rad(B_{H_7})$. Theorem~\ref{thm:nondeg-z4} then yields $\mathrm{AllOnSolvable}(H_7, 4)$.
\end{proof}

\section{Chip-Firing Laplacians on Regular Graphs}\label{sec:sandpile}

For a finite simple graph $G$ on $n$ vertices, let $\deg_G(i) = \sum_j A(G)_{i,j}$ and let $(L(G)x)_i = \deg_G(i) x_i - \sum_{j \sim i} x_j$ denote the chip-firing graph Laplacian.

\begin{theorem}[Regular-Graph Laplacian--Lights Out Identification]\label{thm:sandpile}
Let $G$ be a $d$-regular simple graph on $n$ vertices, and let $k \in \N$ satisfy $k \mid (d + 1)$.
\begin{enumerate}
\item For every $x \in \Z^n$ and every $i \in V$, $k \mid ((L(G)x)_i + (N(G)x)_i)$; i.e., $L(G) \equiv -N(G) \pmod{k}$.
\item Consequently, the $k$-torsion chip-firing kernel coincides identically with the $\Z/k\Z$-Lights Out quiet-pattern group: $\ker_{\Z/k\Z}(L(G)) = \ker_{\Z/k\Z}(N(G))$.
\item If in addition $k \nmid n$, then $\neg\,\mathrm{AllOnSolvable}(G, k)$.
\end{enumerate}
\end{theorem}
\begin{proof}
For any graph $G$ and vector $x$, $(L(G)x)_i + (N(G)x)_i = (\deg_G(i) + 1) x_i$. When $G$ is $d$-regular and $k \mid (d + 1)$, this sum is divisible by $k$, establishing~(1) and~(2). For~(3), $\one \in \ker_\Z(L(G)) \subseteq \ker_{\Z/k\Z}(N(G))$ with $\sum_{i=0}^{n-1} 1 = n \not\equiv 0 \pmod{k}$, so $\neg\,\mathrm{AllOnSolvable}(G, k)$ by symmetry of $N(G)$.
\end{proof}

\begin{corollary}[Petersen Graph Obstruction Modulo $4$]\label{cor:petersen}
The $10$-vertex cubic Petersen graph $P$ ($d = 3$, $4 \mid 3 + 1$, $4 \nmid 10$) satisfies $\neg\,\mathrm{AllOnSolvable}(P, 4)$.
\end{corollary}

\section{Formal Verification Mapping}

All theorems in this paper are machine-verified in zero-dependency Lean~4 (\texttt{v4.23.0}) in the public repository \url{https://github.com/AshishBora/lights-out-lean}, pinned at commit
\begin{center}
\texttt{ae4c9e0a397a55dbe08826579957313cb0b84fd8}.
\end{center}
Building the entire library (\texttt{lake build}) succeeds with $0$ errors, $0$ warnings, and $0$ \texttt{sorry}s. Every declaration depends solely on standard Lean~4 axioms (\texttt{propext}, \texttt{Quot.sound}, plus \texttt{Classical.choice} in \texttt{z4\_kernel\_lift\_iff\_in\_radical}; no \texttt{ofReduceBool} or \texttt{trustCompiler}). Mandatory non-vacuity witness \texttt{example}s are typechecked in \texttt{Statements.lean}.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}llll@{}}
\toprule
\textbf{Result} & \textbf{Module (\texttt{LightsOut/})} & \textbf{Symbol Name} & \textbf{Scope} \\
\midrule
Thm.~\ref{thm:stab-closed}(1) & \texttt{QuantumGraphState} & \texttt{graphGen\_comm} & Uncond. \\
Thm.~\ref{thm:stab-closed}(2) & \texttt{QuantumGraphState} & \texttt{graphStab\_closed\_form} & Uncond. \\
Thm.~\ref{thm:pureY-iff}(1) & \texttt{QuantumGraphState} & \texttt{stabilizer\_is\_pureY\_iff\_quiet} & Uncond. \\
Thm.~\ref{thm:pureY-iff}(2) & \texttt{QuantumGraphState} & \texttt{pureY\_stabilizer\_sign} & $\mathrm{IsF2Quiet}$ \\
Thm.~\ref{thm:pureY-iff}(3) & \texttt{QuantumGraphState} & \texttt{quantumYSign\_linear} & $\mathrm{IsF2Quiet}$ \\
Prop.~\ref{prop:k13} & \texttt{QuantumGraphState} & \texttt{starK13\_negative\_pureY} & Uncond. \\
Lem.~\ref{lem:fredholm} & \texttt{BocksteinBridge} & \texttt{f2\_fredholm} & Uncond. \\
Thm.~\ref{thm:bockstein-lift}(1) & \texttt{BocksteinBridge} & \texttt{bockstein\_symm}, \texttt{\_diag\_eq\_quantumYSign} & $\mathrm{IsF2Quiet}$ \\
Thm.~\ref{thm:bockstein-lift}(2) & \texttt{BocksteinBridge} & \texttt{z4\_kernel\_lift\_iff\_in\_radical} & $\mathrm{IsF2Quiet}$ \\
Thm.~\ref{thm:nondeg-z4} & \texttt{BocksteinBridge} & \texttt{nondegenerate\_bockstein\_implies\_z4\_allon\_solvable} & $\rad(B_G) = \{0\}$ \\
Thm.~\ref{thm:hyp7} & \texttt{BocksteinBridge} & \texttt{hyperbolic7\_separation} & Uncond. \\
Thm.~\ref{thm:sandpile}(1--2) & \texttt{SandpileBridge} & \texttt{laplacian\_eq\_neg\_mulN\_mod\_of\_regular}, \texttt{\_ker\_iff\_} & $d$-reg., $k \mid d+1$ \\
Thm.~\ref{thm:sandpile}(3) & \texttt{SandpileBridge} & \texttt{regular\_sandpile\_allOn\_obstruction} & $d$-reg., $k \mid d+1, k \nmid n$ \\
Cor.~\ref{cor:petersen} & \texttt{SandpileBridge} & \texttt{petersen\_unsolvable\_mod4} & Uncond. \\
\bottomrule
\end{tabular}
\caption{One-to-one mapping between paper results and Lean~4 declarations (\texttt{.lean} omitted) at commit \texttt{ae4c9e0}.}
\label{tab:lean-map}
\end{table}

\end{document}